\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}

\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}

\allowdisplaybreaks
\title[Optimal query complexity for sparse Walsh recovery]{Optimal deterministic query complexity\\ for sparse Walsh recovery of nonnegative signals}
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{1 January 2027}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Optimal deterministic query complexity for sparse Walsh recovery of nonnegative signals},
 pdfkeywords={Decision tree complexity, affine subspaces, Sparse Walsh–Hadamard transform, nonnegative sparse recovery, low-degree Fourier coefficients, adaptive parity queries, noisy population recovery, quadratic twists, Selmer ranks},urlcolor=blue}
\begin{document}
\begin{abstract}
For $k=2^m<2^d$, the minimum worst-case number of adaptive Walsh queries for deterministic recovery of a nonnegative $k$-sparse signal on the binary $d$-cube is $k(d-m+1)-1$. Masks of Hamming weight at most $m+1$ attain this minimum. The lower bound allows unrestricted masks and holds even for uniform laws on affine subspaces of dimension at most $m$. A single algorithm valid at every sparsity pays one additional query in the worst case and uses at most $\min(k,d)$ parallel rounds. At $d=64$ and $k=8$ the two costs are $495$ and $496$, while every fixed design of weight at most four needs at least $635{,}376$ queries. We also give support guarantees under bounded errors and independent bit flips, and recover quadratic-twist Selmer ranks from fixed-field data.
\end{abstract}
\maketitle
\section{The minimum number of adaptive Walsh queries}

Let $d\ge1$ and $f:\F_2^d\to\R_{\ge0}$. The available samples are
\[
  W(u)=\sum_x(-1)^{u\cdot x}f(x),\qquad |u|=\#\{i:u_i=1\}.
\]
Equivalently they are the total $W(0)$ and the hyperplane sums $\sum_{u\cdot x=0} f(x)$, since twice such a sum minus the total is $W(u)$. For a probability distribution these are parity expectations. In the arithmetic application, $u$ is an involution and its weight counts generators used in the involution.

Let $Q_d(k)$ be the deterministic minimax number of queries of $W$ for nonnegative functions supported on at most $k$ points. Let $U_d(k)$ be the minimum worst-case cost on this same class among algorithms required to work on \emph{all} nonnegative functions. The distinction concerns the stopping rule. Both costs include the constant coefficient whenever it is requested.

\begin{thm}\label{opt}
Write $m=\lfloor\log_2 k\rfloor$ and $q=2^m$, with $1\le k<2^d$. Then
\[
 q(d-m+1)-1\ \le\ Q_d(k)\ \le\ 2q-1+k(d-m-1).
\]
The same two bounds increased by one hold for $U_d(k)$. In particular
\[
 Q_d(2^m)=2^m(d-m+1)-1,\qquad U_d(2^m)=2^m(d-m+1).
\]
All upper bounds use masks of weight at most $m+1$. The lower bound for $Q_d(k)$ holds with arbitrary masks even on uniform probabilities on affine subspaces of dimension at most $m$. Both lower bounds persist for integral masses. At full sparsity $Q_d(2^d)=U_d(2^d)=2^d$.
\end{thm}

The lower bound uses a polynomial that records which affine laws survive an adaptive transcript. We first give a procedure that requires no sparsity bound. Its interpolation rule yields the upper bound in Theorem~\ref{opt} and reduces the number of parallel rounds in Theorem~\ref{parallel}.

\begin{thm}\label{main}
There is a deterministic algorithm, given neither support nor sparsity, that recovers $f$ exactly. If $k=|\operatorname{supp} f|\ge1$ and $t_j$ is the number of distinct length-$j$ prefixes in the support, it uses
\begin{equation}\label{bound}
 1+\sum_{j=0}^{d-1}t_j\ \le\ 1+\sum_{j=0}^{d-1}\min(2^j,k)
 \quad\text{samples, each of weight at most}\quad
 r=\min(d,1+\lfloor\log_2 k\rfloor).
\end{equation}
For sparsity at most $k$, no algorithm can guarantee recovery at smaller maximum weight. Every fixed set of masks of weight at most $r$ that determines all these functions contains every mask of weight $r$. Both lower bounds hold for nonnegative integer inputs.
\end{thm}

For $d=64$ and $k=8$, the algorithm uses at most $496$ samples of weight at most four. A fixed design subject to this weight limit needs at least $635376$ samples. Here a sample means one value of $W$. In the statistical application, many such values are estimated from the same observations.

\subsection*{Low-degree information and the cost of finding it}
Wigderson and Yehudayoff \cite[Theorems~1.4--1.5]{WY} construct partial identifiers of width at most $\log_2 k$ for a given population of size $k$. In particular, their acyclic elimination applied to the union of two candidate supports shows why all marginals on at most $\lfloor\log_2(2k)\rfloor$ coordinates suffice for identification. Those marginals and the corresponding low-degree Walsh coefficients determine one another by Fourier inversion. Chen and Moitra \cite[Lemma~1.1]{CM} establish logarithmic-order moment identification for the larger class of mixtures of subcubes. The problem here is to select a small set of individual parity queries at the sharp degree limit when the support is unknown.

Kushilevitz and Mansour \cite{KM} search the Fourier spectrum by prefixes. Cheraghchi and Indyk \cite{CI} give deterministic nonadaptive sparse Walsh approximation. Ghosh and Roy \cite{GR} give randomized exact recovery with $O(dk)$ queries for general sparse spectra. For nonnegative masses our recursion finds the occupied prefixes deterministically, using one new parity per occupied prefix and constraining the weight of every mask. The distinction between query count and query weight matters even for exact data, as the lower bound in Theorem~\ref{main} shows.

For noisy population recovery, De, Saks and Tang \cite{DST} give polynomial-time additive estimation at fixed bit noise. Our support guarantee instead depends on the smallest positive mass and on the conditioning of the occupied prefix sets. Theorems~\ref{main} and \ref{noisy} use the same masks, and Corollary~\ref{flips} bounds the number of independent noisy draws needed to estimate their parities.

\section{An interpolation basis for a known support}

For $T\subseteq\F_2^j$ and a set $B$ of masks write $A(B,T)=((-1)^{u\cdot x})_{u\in B,x\in T}$. The key step takes place on a set of already known prefixes.

\begin{lem}\label{basis}
There is a recursively computable set $B(T)$ of $|T|$ masks with $A(B(T),T)$ invertible. For nonempty $T$ the largest mask weight is at most $\lfloor\log_2|T|\rfloor$. The inverse acts using only additions, subtractions and divisions by two.
\end{lem}
\begin{proof}
Set $B(\varnothing)=\varnothing$ and use the empty mask for the singleton in dimension zero. For $j>0$ let $T_0,T_1$ be the projections onto the first $j-1$ coordinates of the parts ending in $0,1$. Put $U=T_0\cup T_1$ and $I=T_0\cap T_1$. Set
\begin{equation}\label{basisdef}
 B(T)=(B(U)\times\{0\})\ \cup\ (B(I)\times\{1\}).
\end{equation}
The size is right by inclusion-exclusion. Since $|U|\le|T|$ and $2|I|\le|T|$, the weight bound follows by induction.

For an arbitrary signed column $y$ on $T$ extend it by zero. The first set of samples recovers $a_x=y_{x0}+y_{x1}$ on $U$ by induction. Off $I$ this determines $b_x=y_{x0}-y_{x1}$ as $a_x$ or $-a_x$ according to the known last bit. Subtract those contributions from the second set of samples. The remaining values are $A(B(I),I)b|_I$, so they recover $b|_I$ by induction. Halving $a_x\pm b_x$ finishes the inverse.
\end{proof}

At a node of size $t$ the subtraction costs at most $|I|\,|U\setminus I|$ signed additions. This is bounded by $|U|\,|I|$, the number of pairs separated into the two recursive children. Summed over the tree these products are at most $\binom t2$ by telescoping. The other scalar work costs $O(jt)$ since the total sizes at a given depth sum to $t$. These bounds count arithmetic operations with signs supplied by binary dot products, separately from indexing.

\begin{proof}[Reconstruction in Theorem~\ref{main}]
Query $W(0)$ and stop if it is zero. At stage $j$ we know the positive prefix masses $m_x$ on $T\subseteq\F_2^j$. Positivity makes every omitted prefix identically empty. For $u\in B(T)$ query
\[
 W(u,1,0,\ldots,0)
     =\sum_{x\in T}(-1)^{u\cdot x}(m_{x0}-m_{x1}).
\]
Use Lemma~\ref{basis} and split each $m_x$ by the recovered difference. Discard zero children. The queries are distinct since the last nonzero position is $j+1$. This proves \eqref{bound}, with $O(dk^2+d^2k)$ scalar arithmetic operations and $d$ adaptive splitting rounds after the total. All indexing and parity evaluations cost polynomial time in $d,k$ even with individual bit operations.
\end{proof}

The interpolation is integral up to powers of two. For exact integer data every halving in the inverse is exact, since the recovered quantities are sums or differences of integer masses. When samples are supplied with absolute error strictly below $1/2$, rounding each measurement before starting the corresponding inverse gives exact recovery for integer inputs.

\section{Sharpness and adaptivity}

\begin{proof}[Lower bounds in Theorem~\ref{main}]
Choose any $r$-set $R$ of coordinates. On the subcube with coordinates outside $R$ fixed at zero take the indicator of the even parity class and separately that of the odd parity class. Each support has $2^{r-1}\le k$ points. The difference of their Walsh transforms is
\[
   \sum_{x:\,\operatorname{supp}x\subseteq R}
       (-1)^{(u+\mathbf1_R)\cdot x}
  =2^r\,\mathbf1_{\{R\subseteq\operatorname{supp}u\}}.
\]
Thus all smaller masks, even chosen adaptively, give identical data. Under the weight limit $r$ the only separating mask is $\mathbf1_R$. A fixed design must include it for every $R$.
\end{proof}

More generally if a nonadaptive design allows weight $w\ge r$, each mask covers at most $\binom wr$ of these necessary tests. Its size is at least $\binom dr/\binom wr$. At the opposite extreme, for known positive prefix masses with $t$ occupied prefixes and arbitrary real splits into the two children, $t$ samples are necessary for that splitting step. Indeed on a transcript generated by strictly positive splits, fewer than $t$ linear measurements leave a nonzero null direction in the $t$ independent differences. A sufficiently small perturbation in that direction preserves the transcript, including the choices of subsequent masks. This last assertion concerns the individual splitting step.

\section{Proof of the minimax query count}
\begin{proof}[Proof of Theorem~\ref{opt}]
Query the $2q-1$ nonzero masks on the first $m+1$ coordinates. Walsh inversion with the missing constant set to zero gives the prefix masses minus their common average. Since $k<2q$, one prefix is empty. Subtracting the minimum from every entry restores all masses. Continue with Lemma~\ref{basis} for the remaining $d-m-1$ splits. The extra query for $U_d$ follows from Theorem~\ref{main}. At full sparsity, an unqueried coefficient on a strictly positive constant input can be perturbed in either direction without changing the transcript.

For the lower bound suppose first $m\ge1$. Identify $\F_q$ with $\F_2^m$ as a vector space. For $s\in\F_q^d$ and $b\in\F_2^d$ take the law of
\[
 X_i=\langle s_i,Y\rangle+b_i,\quad Y\text{ uniform on }\F_2^m.
\]
Its Walsh answer at $u$ is $(-1)^{b\cdot u}$ if $L_u(s)=\sum_i u_i s_i=0$ in $\F_q$ and zero otherwise. Keep $b=0$ provisionally. Answer zero whenever a surviving $s$ permits it, and $+1$ otherwise. Thus the surviving set is always nonempty. At a leaf it is the nonvanishing set of
\[
 P(s)=\prod_{u:\,\text{answer }0} L_u(s).
\]
Indeed every positive answer was forced by the preceding zero answers. All survivors have the same binary kernel $K=\{u:L_u(s)=0\}$, since their Walsh transforms must agree. Write $h=\operatorname{codim}K\le m$. Positive masks span $K$, for otherwise we can choose a translation $b$ annihilating them but nonzero on some element of $K$. This preserves every answer and changes the law. There are therefore at least $d-h$ positive queries.

Make an invertible binary change of coordinates placing $K$ on the last $d-h$ axes in the mask space, with the dual change in $s$. Reduce the transformed $P$ modulo $s_i^q-s_i$ in each variable. The resulting polynomial has individual degrees below $q$ and total degree at most the number of zero answers. Such representatives are unique by univariate interpolation in succession. Since $P$ vanishes unless $s_{h+1}=\cdots=s_d=0$, its representative is
\[
 R(s_1,\ldots,s_h)\prod_{i>h}(1-s_i^{q-1}),
\]
where $R$ is nonzero and vanishes on every binary dependent tuple.

We claim $\deg R\ge 2^h-1$. This is immediate for $h=0$. The leading coefficient in $s_h$ vanishes on dependent $(h-1)$-tuples by uniqueness of interpolation. By induction its total degree is at least $2^{h-1}-1$. At a tuple where that coefficient is nonzero, every element of the binary span of the preceding entries is a root in $s_h$, giving at least $2^{h-1}$ roots. This proves the claim. Consequently the number of queries is at least
\[
 (d-h)(q-1)+2^h-1+(d-h)
 =(d-h)q+2^h-1\ \ge\ (d-m)q+q-1.
\]
Multiplying the laws by $q$ gives integral examples with the same transcript argument. For $m=0$ the $2^d$ point masses require $d$ binary answers. Finally a universal algorithm must ask for the constant on every path, since adding the constant function one changes no other answer. That query gives no information within the fixed-total family used for the lower bound.
\end{proof}

The polynomial argument is related to the grid covering method of Alon and F\"uredi \cite{AF}. Here a transcript leaves an entire family of possible linear maps, and the term $2^h-1$ accounts for the independence constraint on the remaining variables. For $d=64$ and $k=8$, Theorem~\ref{opt} certifies the costs $495$ and $496$. The first counts individual Walsh coefficients. Converting fixed-field sums to those coefficients by \eqref{decomp} uses the total separately when it is unknown.

\section{Parallel recovery without a sparsity bound}
\begin{thm}\label{parallel}
For support size $k\ge1$, a universal deterministic algorithm uses at most $\min(k,d)$ rounds, at most $1+\sum_{j<d}\min(2^j,k)$ queries and maximum weight at most $\min(d,1+\lfloor\log_2 k\rfloor)$.
\end{thm}
\begin{proof}
Keep an ordered set of chosen coordinates. On its $j$ coordinates let $T_j$ be the occupied projections and $t_j=|T_j|$. Initially $T_0$ consists of the empty word. In one round obtain
\[
 W(u+e_i),\quad u\in B(T_j),\quad i\text{ any unchosen coordinate},
\]
embedding masks in the chosen order and reusing all previously obtained answers. Ask for the total in the first round, stopping for zero mass. Lemma~\ref{basis} gives every one-coordinate split of every current cell. If no split has two positive children, all unchosen bits are constant within each cell and the signal is known. Otherwise append any coordinate producing a genuine split and update the masses. Each continuation increases $t_j$ by at least one, and the last coordinate always completes recovery.

Since $T_{j+1}$ projects onto $T_j$, \eqref{basisdef} retains every earlier basis mask with a zero appended. Thus at most $(d-j)(t_j-t_{j-1})$ fresh masks are needed, with $t_{-1}=0$. Extend the sequence constantly after early stopping. Summing by parts gives $\sum_{j<d} t_j$ masks besides the total. The weight bound follows from Lemma~\ref{basis}.
\end{proof}

The routines \texttt{recover\_optimal} and \texttt{recover\_parallel} implement the two constructions. Parallel recovery accepts a batch oracle, so the round bound applies directly when queries share a communication cost.

\section{Recovering twist ranks from a field tower}

Let $L/F$ be a multiquadratic extension of number fields. Fix generators identifying $G=\Gal(L/F)$ with $\F_2^d$ and identify the dual by $\chi_x(u)=(-1)^{u\cdot x}$. Take $V$ geometric over a finite extension of $\Q_\ell$, meaning continuous, finitely ramified and de Rham above $\ell$. Put $V^!=V^\vee(1)$, and use the Bloch--Kato finite Selmer group $H_f^1$ \cite{BK}. For $F\subseteq M\subseteq L$ define
\[
 R(M)=\ord_{s=0} L_M(V^!,s)+\dim H^0(M,V)
\]
with restriction of coefficients understood. The product uses all finite places, the monodromy operators and geometric Frobenius, with a fixed embedding into $\C$. By the mixed order formula of OpenAI \cite[Theorem~1.1]{OAI}, $R(M)=h_f^1(M,V)$.

\begin{thm}\label{arith}
Suppose exactly $k\ge1$ of the numbers
\[
      f(x)=h_f^1(F,V\otimes\chi_x)
\]
are positive. They are all determined constructively by $R(L)$ and at most $\sum_{j<d}\min(k,2^j)$ values $R(L^{\langle u\rangle})$ where $0<|u|\le r$ as in \eqref{bound}. For pure coefficients of weight $-1$ the invariant terms vanish. In particular the inputs then consist of orders alone.
\end{thm}
\begin{proof}
For $H\le G$ we have
\begin{equation}\label{decomp}
 R(L^H)=\sum_{x:\chi_x|_H=1} f(x).
\end{equation}
Indeed the permutation representation on $G/H$ is the direct sum of these characters. Invariants add by Frobenius reciprocity, and finite Euler products multiply by Artin formalism, including ramified places. For the latter one can use the local induction identity on the inertia-fixed monodromy kernel: each orbit of Frobenius on the inertia orbits contributes a determinant of its return map, with the variable raised to the residue degree. Equivalently \eqref{decomp} is the finite-condition form of Shapiro's lemma. The two types of input give $W(0)$ and $2R(L^{\langle u\rangle})-R(L)$, respectively. Apply Theorem~\ref{main}. A pure coefficient of weight $-1$ has no trivial constituent after a finite restriction, by the weight at an unramified place.
\end{proof}

For the Tate module of an abelian variety the same reconstruction applies directly to Mordell--Weil ranks, by decomposing the rationalized group of points over $L$ into its sign spaces. Here the queries are counts of field-rank data. The fields have degree $2^{d-1}$ over $F$ for nonzero masks, so the saving is in the number of measurements when subfield data are available.

\section{Sharpness on geometric coefficients}

One might expect arithmetic restrictions on $f$ to reduce the required weight. The following realization keeps $L$ fixed.
\begin{thm}\label{real}
For every totally real multiquadratic extension $L/\Q$ of degree $2^d$, $d\ge1$, every function $\F_2^d\to\Z_{\ge0}$ is the twist profile in Theorem~\ref{arith} of a geometric coefficient $V$ over $\Q_\ell$ satisfying $H^0(L,V)=0$. For a given total mass the dimension of $V$ can be kept fixed. Thus the sharp weight and nonadaptive lower bounds apply to the oracle of subfield orders alone on this class.
\end{thm}
\begin{proof}
Write $T=\Q_\ell(1)$ and $N=2^d$. Over $L$ we have
\[
     H_f^1(L,T)=\mathcal O_L^\times\otimes_\Z\Q_\ell
       \simeq\bigoplus_{\chi\ne1}\Q_\ell(\chi)
\]
as $G$-modules by Kummer theory and Dirichlet's unit theorem. Indeed the real logarithms identify the real character with the regular character minus the trivial one, which determines the split rational $\ell$-adic representation. We also have $H_f^1(L,\Q_\ell)=0$ by strict weights \cite[\S2]{OAI}.

Fix a nontrivial character $\eta$ and let $B$ be the sum of the other nontrivial characters. Take an equivariant embedding $B\to H_f^1(L,T)$ with cokernel $\Q_\ell(\eta)$. It defines an extension over $\Q$
\[
          0\longrightarrow T\longrightarrow V_0
                    \longrightarrow B\longrightarrow0 .
\]
Indeed inflation-restriction identifies the global extension group in continuous cohomology with the $G$-invariants of the extension group over $L$, since positive cohomology of the finite group on rational vector spaces vanishes. The extension over $L$ is geometric, and the de Rham property descends along finite extensions. Ramification is finite since the extension over $L$ comes from units.

The boundary $B\to H^1(L,T)$ is precisely the embedding, so $H^0(L,V_0)=0$. Every finite class of $V_0$ maps to zero in $H_f^1(L,B)$, hence lifts in ordinary cohomology to $T$. The lift is finite at every place. In fact at places away from $\ell$ the extension of trivial lines by $T$ splits on inertia, while above $\ell$ it splits after tensoring with the crystalline period ring. In both cases the map from $T$ into $V_0$ is split after applying the coefficient change used in the finite condition. A class mapping to zero after that change for $V_0$ therefore does so for $T$. Consequently
\[
 H_f^1(L,V_0)=H_f^1(L,T)/B\simeq\Q_\ell(\eta).
\]
Taking invariants under finite descent identifies the twist profile with the multiplicities here. To see the finite condition under descent, restriction on cohomology after tensoring with the crystalline period ring is injective by averaging, and away from $\ell$ the same holds for restriction to a finite-index subgroup of inertia. Thus $V_0$ realizes one unit mass at $\eta$. Twisting translates it to any character, and direct sums realize every desired profile in dimension $(N-1)\sum f(x)$. All constructed objects have zero invariants over $L$ and hence over all subfields.
\end{proof}

\section{An example and an independently readable certificate}

Consider three generators, listing bits from the first generator to the third. Suppose a field-rank computation gives $W(0)=6$. The following table lists the fixed-field data $R$ and the equivalent Walsh samples in order of use.
\[
\begin{array}{c|c|r|r}
 \text{stage}&u&R(L^{\langle u\rangle})&W(u)\\ \hline
 0&100&3&0\\
 1&010&5&4\\
  &110&2&-2\\
 2&001&4&2\\
  &101&1&-4\\
  &011&3&0
\end{array}
\]
The first split gives masses $3,3$. The next two differences are $(4-2)/2=1$ and $(4+2)/2=3$, leaving masses $2,1,3$ on $00,01,10$. At the last stage the mask set before appending a one is $\{00,10,01\}$. The differences on the three prefixes are $-2,1,3$, so the only positive masses are $2,1,3$ on $001,010,100$. In particular the omitted parity $111$ is forced to have Walsh value $-6$.

A transcript can certify reconstruction without rerunning a search. From proposed nonnegative masses compute the occupied prefixes, form the corresponding mask sets, and check the total and all listed parity sums. At each stage Lemma~\ref{basis} forces the next masses for \emph{every} nonnegative input agreeing with the certificate, including inputs of larger sparsity. Thus even the sparsity of the answer is certified by the measurements. In the example this certifies that the other five twists have rank zero.

The accompanying \nolinkurl{18_sparse_twists.py} implements both query conventions with rational arithmetic. Bit zero represents the first generator, so $100$ in the table is integer mask $1$. The routines \texttt{recover} and \texttt{twists} take the dimension and a callback for the measurements and return only nonzero entries. The latter uses mask zero for the datum over $L$.

\section{Noise and partial observations}

The query count in Theorem~\ref{main} also permits a stable reconstruction. The relevant condition number involves only a single prefix set at a time. For nonempty $T$ put
\[
 C_T=A(B(T),T)^{-1},\qquad
 \kappa_x(T)=\sum_{u\in B(T)} |(C_T)_{xu}|,\qquad
 \kappa(T)=\max_{x\in T}\kappa_x(T).
\]
For a nonzero signal $g\ge0$ let $T_j$ be its occupied prefixes and $K=\max_{0\le j<d}\kappa(T_j)$. This quantity is at least one since each row recovers a unit mass from samples of absolute value one.

\begin{thm}\label{noisy}
Suppose an oracle differs from the Walsh transform of $g$ by at most $\epsilon$ on each mask of its exact reconstruction path. If every nonzero mass exceeds $2K\epsilon$, the support is recovered using precisely the masks of Theorem~\ref{main}. The error in each recovered mass with parent $x$ is at most $\kappa_x(T_{d-1})\epsilon$. The algorithm requires only $\epsilon$, with no prior knowledge of $K$ or the sparsity. Always $K\le 2^k-1$, where $k$ is the sparsity of $g$. For a complete subcube on free coordinates $K=1$.

At the last split with parent set $T$ and known parent masses, the exact worst-case error for either child of $x$ from these masks is $\kappa_x(T)\epsilon/2$ if all parent masses are at least $\kappa(T)\epsilon$.
\end{thm}
\begin{proof}
The recursion \eqref{basisdef} shows by induction that $B(S)\subseteq B(T)$ for $S\subseteq T$. In particular, since $T_{j+1}\subseteq T_j\times\{0,1\}$,
\[
 B(T_{j+1})\subseteq B(T_j)\times\{0,1\}.
\]
Thus at stage $j$ every mask in $B(T_j)$ with zero suffix is already in the transcript. Start with the noisy total, stopping if it is at most $\epsilon$. At each stage query just the appended-one masks. For $b=0,1$ form the vector
\[
 C_{T_j}\left(\frac{\widetilde W(u,0)+(-1)^b\widetilde W(u,1)}2\right)_{u\in B(T_j)}
\]
with trailing zeros suppressed. This recovers the masses of children ending in $b$ to the stated row errors. Retain the child of $x$ exactly when the estimate exceeds $\kappa_x(T_j)\epsilon$. By induction the selected sets agree with the true ones. No estimate from a previous split enters the next linear solve.

For the universal bound write $L(T)=\|C_T\|_{\infty\to1}$, with $L(\varnothing)=0$. On unit bounded input the first inverse in Lemma~\ref{basis} costs at most $L(U)$ in total absolute mass. The residual on $I$ is bounded coordinatewise by $1+L(U)$. After recombination,
\[
 1+L(T)\le (1+L(U))(1+L(I)).
\]
If $I$ is empty the projection simply removes a coordinate without changing this norm. Induction starting at a singleton gives $L(T)\le2^{|T|}-1$. On a subcube the basis restricts to a full Walsh matrix up to signs and ordering, so every inverse row has absolute sum one.

With known parent masses, only the appended-one data are needed, giving the factor $1/2$. Conversely choose a sign vector $s$ matching row $x$ of $C_T$. Give the two possible signals child differences $\pm\epsilon C_Ts$ with those same parent masses. They are nonnegative after splitting and all earlier measurements coincide. Zero for every final appended-one sample is consistent with both signals. Their child masses at $x$ differ by $\epsilon\kappa_x(T)$, proving optimality.
\end{proof}

An additional nonnegative tail of total mass $\eta$ is allowed by increasing the oracle error to $\epsilon+\eta$. For sparse population recovery with bit noise there is a sampling consequence that uses the same observations at every stage. In the next result the number of coordinates observed per individual is unrestricted.

\begin{cor}\label{flips}
Let $g$ be a probability on $k$ points. Observe $n$ independent draws with independent bit flips of known probability $p<1/2$. Put $Q=1+\sum_{j<d}\min(2^j,k)$, take $r$ from \eqref{bound}, and fix $0<\alpha<1$. If
\[
 n\ge \frac{2\log(2Q/\alpha)}{\epsilon^2(1-2p)^{2r}},
\]
then, with probability at least $1-\alpha$, the conclusions of Theorem~\ref{noisy} hold under its mass condition. Only $Q$ empirical parities of weight at most $r$ are needed.
\end{cor}
\begin{proof}
Divide each empirical parity by $(1-2p)^{|u|}$ to remove the bias. Hoeffding's inequality gives failure probability at most $2\exp(-n\epsilon^2(1-2p)^{2r}/2)$ for each fixed mask of weight at most $r$. Take the union bound over the deterministic exact path for $g$. On the resulting event the algorithm follows that path by Theorem~\ref{noisy}, even though the same data are reused adaptively.
\end{proof}

For example, the eight masses in the $64$-bit demonstration of \nolinkurl{18_sparse_twists.py} fill the subcube on the first three bits. Every prefix has condition number one. The routine \texttt{recover\_noisy} computes the absolute row sums by applying the inverse to unit vectors, which takes polynomial time. Its error thresholds use the actual prefix sets.

\end{document}